\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=26mm,headheight=14pt,headsep=13pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor,graphicx}
\definecolor{ink}{rgb}{0.10,0.17,0.22}
\definecolor{teal}{rgb}{0,0.34,0.34}
\definecolor{rulegray}{rgb}{0.52,0.61,0.65}
\usepackage[unicode=true,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=teal,bookmarksopen=false]{hyperref}
\newcommand{\ResearchSetup}[5]{%
  \title{#1}\author{#2}\date{}%
  \hypersetup{pdftitle={#1},pdfauthor={#2},pdfsubject={#4. #5}}%
  \def\ResearchTitle{#1}\def\ResearchAuthor{#2}%
  \def\ResearchShort{#3}\def\ResearchArea{#4}\def\ResearchStage{#5}}
\newcommand{\ResearchOpening}{%
  \markboth{\ResearchShort}{\small\itshape\ResearchShort\hfill\ResearchArea\qquad}%
  \thispagestyle{plain}%
  \pdfbookmark[1]{\ResearchTitle}{firstpage}%
  \begin{center}
  {\small\sffamily\color{teal}\MakeUppercase{\ResearchStage}\quad / \quad\MakeUppercase{\ResearchArea}\par}
  \vspace{8pt}
  {\LARGE\bfseries\ResearchTitle\par}
  \ifx\ResearchAuthor\empty\else\vspace{7pt}{\large\ResearchAuthor\par}\fi
  \end{center}}

\newcommand{\ResearchAdrian}{Adrián Castro Puertas}
\ResearchSetup{Consecutive starts and common second terms\texorpdfstring{\\}{ }in four-term arithmetic progressions}{\ResearchAdrian}{Consecutive starts and common second terms}{Combinatorics}{Preprint}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N_0}
\newcommand{\wharf}[2]{\href{https://github.com/AbrahamCete/erdos-195-lean/blob/52845213c1f0d48a6311c207e6743b95acd8de8d/Erdos195/#1.lean}{\texttt{#2}}}
\begin{document}
\ResearchOpening
{\centering\small\href{https://orcid.org/0009-0002-2789-4772}{ORCID 0009-0002-2789-4772}\par}
\begin{abstract}
Let $S$ be a set of $n$ integers and $H$ a positive integer.
We find $H+1$ consecutive starts $a$ in $[-400H,7H]$ and at least
$n/(6(28H+1))$ second terms $b\in S$ common to all these starts.
For every such pair, both closed intervals of radius $4H$ about
$2b-a$ and $3b-2a$ miss $S$. For each fixed $H$ we construct arbitrarily
large sets where the usable fraction is at most $1/(H+1)+o(1)$, even with
a separate start in this range for each $b$ and only the first gap.
For fixed $H$ we deduce necessary comparisons at every sufficiently
late cut of a listing of the integers avoiding ordered four-term
progressions. Whether such a listing exists remains open.
\end{abstract}

\section{Moving the start}

When the start $a$ of a progression moves one step and the second term
$b$ stays fixed, the last two terms move by different amounts.
\[
\begin{array}{cccc}
a   & b & 2b-a   & 3b-2a\\
a+1 & b & 2b-a-1 & 3b-2a-2
\end{array}
\]
How many $b$ in a finite set $S$ keep both last terms outside $S$?
Two adjacent starts can give very different answers. For an integer $N\ge1$
take $S=\{6\cdot 2^j:j=0,\ldots,N-1\}$. At $a=1$ all $N$ choices work,
since neither last term is divisible by three. At $a=0$ only the
largest $b$ works, since otherwise $2b\in S$.

Can we retain many choices of $b$ throughout an interval of starts
if we also require gaps around both last terms? All intervals are in $\Z$
with finite endpoints included. Write
\[
 c=2b-a,\qquad d=3b-2a,\qquad D_H(x)=[x-4H,x+4H].
\]

\begin{theorem}[Common second terms]\label{finite}
Let $S\subset\Z$ be finite, $n=|S|$, and let $H\ge1$ be an integer.
There are an integer $0\le z\le400H$ and a set $B\subseteq S$ with
\[
             I=[6H-z,7H-z],\qquad |B|\ge\frac{n}{6(28H+1)}
\]
such that for every $(a,b)\in I\times B$,
\begin{equation}\label{holes}
                  S\cap\bigl(D_H(c)\cup D_H(d)\bigr)=\varnothing.
\end{equation}
\end{theorem}

We impose no order on $S$, and the starts need not lie in $S$.
We count at one start in an enlarged set and translate back. Section~4
uses this step to recover the same order from Montero Canete \cite[Theorem~5]{montero}.

Ledesma M\'arquez \cite[\texttt{Board.crop}]{ledesma} bounds from below
the number of columns common to any subset of a board's rows.
Those rows need not be consecutive, and the sites can be widely spaced.
Here both neighbourhoods must be entirely empty.

\newpage
\section{One enlargement and the cost of the gaps}\label{secproof}

The count at a single start uses the residue restrictions in the
finite-cut arguments of L\'opez Sanz \cite[\S2]{sanz} and Montero
Canete \cite{long,montero}. We apply it after enlarging the set.

\begin{proof}[Proof of Theorem~\ref{finite}]
Put $E=S+[0,28H]$. Among the $6|E|$ pairs
$(t,x)\in[-5,0]\times E$, at most $3|E|$ have $2x-t\in E$.
Indeed each destination fixes the parity of $t$, leaving at most
three choices, each determining $x$. Likewise at most $2|E|$ pairs
have $3x-2t\in E$, since this destination fixes $t$ modulo three.
At least $|E|$ pairs survive both exclusions. Hence some $t$ has a set
$T\subseteq E$ of at least $|E|/6$ points $x$ satisfying
\[
                    2x-t\notin E,\qquad 3x-2t\notin E.
\]

The $28H+1$ translates $S+j$, $0\le j\le28H$, cover $T$. Choose
one with largest intersection with $T$. Then
\[
 B=\{b\in S:b+j\in T\},\qquad
 |B|\ge\frac{|T|}{28H+1}\ge\frac{n}{6(28H+1)}.
\]
We must allow for $j$ being close to either end of $[0,28H]$.
We move the starts in the direction with more space. Write
$a=t-j+u$. For $b\in B$, $q=2,3$ and $|w|\le4H$, a hit
$s=qb-(q-1)a+w\in S$ would give
\begin{equation}\label{shift}
             q(b+j)-(q-1)t-s=j+(q-1)u-w .
\end{equation}
Choose $z$ as below. As $a$ runs through $[6H-z,7H-z]$, the third
column gives the range of $u$. The last two columns bound the
right side of~\eqref{shift}.
\[
\begin{array}{@{}lllll@{}}
\toprule
 j&z&u&q=2&q=3\\
\midrule
 j\le14H &2H+j-t &[4H,5H]   &[j,j+9H] &[j+4H,j+14H]\\
 j>14H   &11H+j-t&[-5H,-4H] &[j-9H,j] &[j-14H,j-4H]\\
\bottomrule
\end{array}
\]
In each case the last two ranges lie in $[0,28H]$. Thus
$q(b+j)-(q-1)t\in s+[0,28H]\subseteq E$, contradicting $b+j\in T$.
This translation works whenever the two exclusions hold for
$t\in[-191,0]$, since $0\le z\le39H+191\le400H$.
\end{proof}

\begin{proposition}\label{sharp}
For integers $H,L\ge1$ the set
\[
 S=[1,LH]\ \cup\ \{jH:-402\le j\le 2L+402,\ j\in\Z\}
\]
has size $LH+L+805$. At most $L+805$ elements $b\in S$ admit even
one $a\in[-400H,7H]$ with $S\cap D_H(2b-a)=\varnothing$.
\end{proposition}
\begin{proof}
Exactly $L$ of the $2L+805$ multiples lie in $[1,LH]$.
For $b$ in that interval we have $2-7H\le c\le(2L+400)H$.
Thus $H\lfloor c/H\rfloor$ is one of the multiples and lies within
$H-1$ of $c$. Only elements outside $[1,LH]$ can work.
\end{proof}

For fixed $H$, the upper fraction $(L+805)/(LH+L+805)$ tends to
$1/(H+1)$ as $L\to\infty$. Theorem~\ref{finite} thus guarantees a fraction of order $1/H$ in this regime.
Even one gap with separate starts can force this loss. For $n>0$ we
always get at least one partner, however large $H$ is.
The example gives no upper bound for prefixes of an avoiding listing.

\newpage
\section{What a cut in a listing forces}

A listing is a bijection $f:\N\to\Z$ with rank $r=f^{-1}$.
Its first $n$ entries form the prefix $S=\{x:r(x)<n\}$. We say $r$ avoids
ordered four-term progressions if there are no $a\in\Z$ and nonzero
$t\in\Z$ of either sign with
\[
            r(a)<r(a+t)<r(a+2t)<r(a+3t).
\]
If $a,b$ appear in order while $c,d$ remain unseen, avoidance forces $d$
before $c$. See Thompson's binary-tail certificates
\cite[Definition~3]{thompson} and Feingold's graph of obligations
\cite[Lemma~1]{feingold}.

\begin{theorem}[Interior ranks]\label{cut}
Let $r:\Z\to\N$ be injective and avoid ordered four-term
progressions. Let $n,m\in\N$, let $H\ge1$ be an integer and set
$S=\{x:r(x)<n\}$. Suppose
\begin{equation}\label{early}
 |S|=n,\qquad\max_{-400H\le a\le7H}r(a)<m,\qquad 18(28H+1)m<n .
\end{equation}
There are an integer $0\le z\le400H$ and a set $B\subseteq S$ with
$|B|>m$ such that, for $I=[6H-z,7H-z]$, each $(a,b)\in I\times B$
satisfies~\eqref{holes} and
\begin{equation}\label{order}
 r(a)<m\le r(b),\qquad r(b)+m<n,\qquad n\le r(d)<r(c).
\end{equation}
\end{theorem}
\begin{proof}
Theorem~\ref{finite} gives more than $3m$ second terms.
Discard those with ranks below $m$ or at least $n-m$. By injectivity
each group has at most $m$ terms. Since $I\subseteq[-400H,7H]$,
each remaining $b$ follows every start. Both continuations have
rank at least $n$ by~\eqref{holes}. The step $b-a$ is nonzero, so
avoidance rules out $r(c)<r(d)$ and injectivity rules out equality.
\end{proof}

\begin{corollary}\label{eventual}
Fix an integer $H\ge1$. In any listing avoiding ordered four-term
progressions, the conclusion of Theorem~\ref{cut} holds at every
sufficiently large cut $n$ with $m=\lfloor n/(36(28H+1))\rfloor$.
\end{corollary}
\begin{proof}
Bijectivity gives $|S|=n$. Write $M$ for the maximum in~\eqref{early}.
For $n\ge36(28H+1)(M+1)$ we have $m>M$ and
$18(28H+1)m\le n/2<n$.
\end{proof}

Each such cut gives at least \mbox{$(H+1)(m+1)$} distinct comparisons, since
$a=3c-2d$ and $b=2c-d$. They may share endpoints. For adjacent starts
$a,a+1\in I$ the same $b$ gives $r(d)<r(c)$ and $r(d-2)<r(c-1)$.
Only the order of the centres uses avoidance. The gaps give no such
order for arbitrary shifts. Both $I$ and $B$ may change with the cut.

Lopez \cite[Theorems~1 and~10]{lopez} obtains opposing demands that can
persist across further arrivals. Corollary~\ref{eventual} requires neither
opposition nor persistence.

\paragraph{Erd\H os problem 195.}
The \href{https://www.erdosproblems.com/195}{question} asks which lengths
are forced. The first entry $a$ and first $b>a$ force three since $2b-a>b$
comes later. Adenwalla \cite[Theorem~1]{aden} avoids five. Four remains open
on $\Z$. Ho \cite{ho} avoids four on the positive integers.

Thompson \cite[Theorem~1]{thompson} avoids fours from any finite set of
starts. Roma-Shem \cite[Theorem~$A''$]{roma} avoids all fours meeting
$[-M,M]$, and Alegria Lino \cite[\S1]{alegria} can also put this interval
first. Taking $M=400H$ suffices for a fixed $H$.

A single listing containing an ordered four can satisfy the conclusion of
Corollary~\ref{eventual} for every $H$. Take a listing with finitely many
ordered fours per start \cite[\texttt{HalfLine}]{ledesma}, \cite[\S\S1--3]{local}.
Reorder a finite prefix to begin $0,1,2,3$. Each new four uses at least
two prefix entries, which determine it once their slots are fixed. Hence
only finitely many are added. For fixed $H$ take $n$ beyond all fours
starting in $[-400H,7H]$. A violation of $r(d)<r(c)$ in the proof
would produce another such four ending after the cut.

\newpage
\section{A deduction from an earlier theorem}

Montero Canete \cite[Theorem~5]{montero} allows different partners at each
anchor. One anchor and the translation in Section~\ref{secproof} recover the
order of Theorem~\ref{finite} for $n\ge384$.

Take the larger of $E\cap[1,\infty)$ and $E\cap(-\infty,-192]$
for $E=S+[0,28H]$. Its size is $N\ge(n-192)/2\ge n/4\ge96$.
Each maximal run in $E$ has length at least $28H+1\ge29$. Cutting to a ray
truncates at most one run, so there are at most $N/29+1$ runs.
Each contributes at most one to the parity imbalance, giving at most
$(N+N/29+1)/2\le2N/3$ points of either parity.

Map the chosen part above 192 by $y=x+192$ or $y=1-x$, respectively.
List the images in any order after the anchors $1,\ldots,192$. In \cite[Theorem~5]{montero}
use the positive ray, $M=192$, $h=k=1$, $K=5$, $2^K=32$ and
$\delta=1/3$. Every residue modulo 192 has an early anchor and
$4(3/4)^{16}\le1/6$. Before the optional thinning, an anchor $a'$ has at least
$\delta N/(12\cdot32)=N/1152$ partners $y>192$
for which $2y-a'$ and $3y-2a'$ are absent from the word.

Both targets exceed 192, so their preimages lie on the selected ray and
miss $E$. Inverting preserves progressions and gives $t=a'-192$ or
$t=1-a'$ in $[-191,0]$. A common translate and~\eqref{shift} give at least
$n/(4608(28H+1))$ partners, with a weaker constant than in Section~\ref{secproof}.

\paragraph{Verification and contributions.}
Lean 4.8.0 checks the four numbered results. Run
\texttt{python3 -I -B anc/verify.py} with the matching mathlib
as described in that file. The opening example, limit, comparison count,
failure of the converse and Section~4 are hand arguments.
The author directed the work, set its scope and takes responsibility.
He understands the scope and checked one numerical instance of Theorem~1.
He did not verify the general proof. OpenAI Codex developed the initial
argument, wrote the paper, checked sources and completed the formalisation.
During review, ChatGPT Pro (6.3 Astra Pro) supplied the shorter proof, its
Lean code, the opening example, the reduction and the basis of the replay
tool. It also reassessed the revised proof. There was no independent peer review.

\end{document}